\documentclass[11pt]{amsart}
\usepackage[margin=1.2in]{geometry}
\usepackage{amssymb,amsmath,mathtools}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{notation}[theorem]{Notation}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Sbar}{\overline{S}}
\newcommand{\kbar}{\overline{k}}

\title{Semisimplicity of Frobenius on supersingular surfaces}
\author{Shubhodip Mondal}
\address{Department of Mathematics, Purdue University, 150 N. University Street, West Lafayette, IN 47907, USA}
\email{mondalsh@purdue.edu}

\begin{document}

\begin{abstract}
This note records some observations of the author on OpenAI's recent release of mathematical manuscripts, and the author makes no claims of originality in it. Let $S$ be a smooth projective surface over a finite field which is supersingular, in the sense that all slopes of Frobenius on its second crystalline cohomology are equal to one. Using the Tate conjecture for divisors established in that release, together with Kronecker's theorem, we observe that Frobenius acts semisimply on the cohomology of $S$ and that the second cohomology of $S$ is spanned by divisor classes.
\end{abstract}

\maketitle

\section{Introduction}

\begin{definition}\label{def-ss}
Let $k=\F_q$ with $q=p^a$, let $\kbar$ be an algebraic closure of $k$, and let $S$ be a smooth projective geometrically connected surface over $k$. We say that $S$ is \emph{supersingular} if all slopes of Frobenius on the $F$-isocrystal $H^2_\crys(S_{\kbar}/W(\kbar))[1/p]$ are equal to $1$. This is Artin's notion \cite{Art74}.
\end{definition}

\begin{definition}\label{def-index}
Let $H$ be a finite-dimensional vector space over a field of characteristic zero, and let $T$ be an endomorphism of $H$. For $r\geq1$, the \emph{Bockstein map} of $(H,T^r)$ is the map $\ker(T^r)\to\mathrm{coker}(T^r)$ induced by the identity of $H$. The \emph{Bockstein convergence index} of $(H,T)$ is the least integer $r\geq1$ for which this map is an isomorphism. Equivalently, it is the largest size of a Jordan block of $T$ with eigenvalue $0$, or $1$ if $0$ is not an eigenvalue of $T$. In particular, the index is $1$ if and only if $T$ acts semisimply on its generalized $0$-eigenspace.

Let $k=\F_q$ with $q=p^a$, and let $Y$ be a smooth proper variety over $k$. For a prime $\ell\neq p$, let $\Phi$ be geometric Frobenius on $H^2_\et(Y_{\kbar},\Ql(1))$, and let $\varphi$ be the crystalline Frobenius on $H^2_\crys(Y/W(k))[1/p]$. We define the Bockstein convergence indices of $H^2$ of $Y$ by
\begin{align*}
\nu_\ell(Y)&=\text{the index of }\bigl(H^2_\et(Y_{\kbar},\Ql(1)),\ \Phi-1\bigr),\\
\nu_p(Y)&=\text{the index of }\bigl(H^2_\crys(Y/W(k))[1/p],\ q^{-1}\varphi^a-1\bigr).
\end{align*}
These maps are the rational versions of the Bockstein maps studied for complexes in \cite{Mon}.
\end{definition}

\begin{remark}\label{rem-families}
In unpublished work, the author previously proved, unconditionally, that the Bockstein convergence index is constant in a family of supersingular surfaces. By \cite[Thm.~1.1]{Ope26}, this index is in fact equal to $1$ everywhere. Indeed, let $X\to B$ be a smooth projective morphism with geometrically connected fibers, where $B$ is of finite type over $\F_p$, and assume that every fiber is a supersingular surface. For every closed point $b\in B$, the fiber $X_b$ is a smooth projective geometrically connected supersingular surface over the finite field $\kappa(b)$, so Corollary~\ref{cor-index} below gives $\nu_\ell(X_b)=\nu_p(X_b)=1$. In forthcoming work, we will show that in a general smooth proper family the Bockstein convergence index is constant ``almost everywhere'', in a sense made precise there. These results will be released together with some results on the Tate conjecture in families.
\end{remark}

\begin{theorem}\label{main}
Let $k=\F_q$ with $q=p^a$, and let $S$ be a smooth projective geometrically connected surface over $k$ which is supersingular in the sense of Definition~\ref{def-ss}. Put $\Sbar=S_{\kbar}$. Then the following hold.
\begin{enumerate}
\item For every prime $\ell\neq p$ and every $i$, geometric Frobenius acts semisimply on $H^i_\et(\Sbar,\Ql)$.
\item For every prime $\ell\neq p$, the first Chern class map $c_1\colon\NS(\Sbar)\otimes\Ql\to H^2_\et(\Sbar,\Ql(1))$ is an isomorphism. In particular, the Picard number of $\Sbar$ equals the second Betti number of $S$.
\item There is $m\geq1$ such that $\varphi^{am}=q^m$ on $H^2_\crys(S/W(k))[1/p]$, where $\varphi$ is the crystalline Frobenius. In particular, the $W(k)[1/p]$-linear map $\varphi^a$ is semisimple there.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor-index}
Let $k=\F_q$, and let $S$ be a smooth projective geometrically connected surface over $k$ which is supersingular in the sense of Definition~\ref{def-ss}. Then $\nu_\ell(S_{k'})=\nu_p(S_{k'})=1$ for every prime $\ell\neq p$ and every finite extension $k'$ of $k$.
\end{corollary}

\begin{proof}
Supersingularity depends only on $S_{\kbar}$, so $S_{k'}$ is supersingular and Theorem~\ref{main} applies to it. By part (1) of Theorem~\ref{main} for $i=2$, geometric Frobenius of $k'$ is semisimple on $H^2_\et(S_{\kbar},\Ql(1))$. Write $|k'|=q'=p^{a'}$. By part (3) applied to $S_{k'}$, the $W(k')[1/p]$-linear map $\varphi^{a'}$ is semisimple on $H^2_\crys(S_{k'}/W(k'))[1/p]$, and hence so is $q'^{-1}\varphi^{a'}$. In both cases the operator minus the identity is semisimple, so its index is $1$ by Definition~\ref{def-index}.
\end{proof}

\begin{remark}\label{rem-source}
Theorem~\ref{main} is an observation on the recent release \cite{Ope26}. It uses only Theorem~1.1 of \cite{Ope26}, through the semisimplicity at roots of unity recorded in \cite[Cor.~14.1]{Ope26}. The consequences for supersingular surfaces are not stated in \cite{Ope26}. Before \cite{Ope26}, Theorem~\ref{main} was available for surfaces for which the Tate conjecture for divisors was known over all finite extensions of the base field, for instance abelian surfaces and products of curves \cite{Tat66} and K3 surfaces \cite{Cha13, Mau14, MP15, KMP16}. In Section~3 we also note that the Artin--Tate formula, which is \cite[Cor.~14.1]{Ope26}, gives an affirmative answer to \cite[Question~7.5]{Mon}.
\end{remark}

\section{Proof}

\begin{notation}\label{notation}
Let $k=\F_q$ with $q=p^a$, let $S$ be a smooth projective geometrically connected surface over $k$, and put $\Sbar=S_{\kbar}$. For a prime $\ell\neq p$, let $\Phi$ denote geometric Frobenius acting on $H^i_\et(\Sbar,\Ql)$, and put $P_i(T)=\det(1-\Phi T\mid H^i_\et(\Sbar,\Ql))$. Put $K_0=W(k)[1/p]$ and $H^i_\crys=H^i_\crys(S/W(k))\otimes_{W(k)}K_0$, with $\sigma$-semilinear Frobenius $\varphi$. Let $v$ be the valuation on $\overline{\Q}_p$ with $v(p)=1$.
\end{notation}

We use two standard facts about the polynomials $P_i(T)$ of Notation~\ref{notation}.
\begin{enumerate}
\item[(F1)] By \cite[Thm.~1]{KM74}, $P_i(T)$ lies in $\Z[T]$ and is independent of $\ell$; moreover $P_i(T)=\det(1-\varphi^aT\mid H^i_\crys)$.
\item[(F2)] By \cite{Del74}, every reciprocal root $\alpha$ of $P_i(T)$ satisfies $|\iota(\alpha)|=q^{i/2}$ for every embedding $\iota\colon\overline{\Q}\to\C$.
\end{enumerate}

\begin{lemma}[Kronecker]\label{kronecker}
Let $\beta$ be an algebraic integer such that $|\iota(\beta)|=1$ for every embedding $\iota\colon\Q(\beta)\to\C$. Then $\beta$ is a root of unity.
\end{lemma}

\begin{proof}[Sketch]
Let $d=[\Q(\beta):\Q]$. For each $n\geq1$, the characteristic polynomial of $\beta^n$ over $\Q$ is monic in $\Z[T]$ of degree $d$, and all of its roots have absolute value $1$, so its coefficients are bounded in terms of $d$ alone. Hence only finitely many polynomials occur, the powers $\beta^n$ take finitely many values, and $\beta^{m}=\beta^{n}$ for some $m>n$. Since $\beta\neq0$, $\beta$ is a root of unity.
\end{proof}

\begin{proposition}\label{eigenvalues}
Let $S$, $\Phi$ and $P_2(T)$ be as in Notation~\ref{notation}, and assume that $S$ is supersingular in the sense of Definition~\ref{def-ss}. Then every eigenvalue of $\Phi$ on $H^2_\et(\Sbar,\Ql(1))$ is a root of unity.
\end{proposition}

\begin{proof}
The eigenvalues of $\Phi$ on $H^2_\et(\Sbar,\Ql(1))$ are the numbers $\beta=\alpha/q$, where $\alpha$ runs through the reciprocal roots of $P_2(T)$. We check that $\beta$ satisfies the hypotheses of Lemma~\ref{kronecker}.
\begin{enumerate}
\item \emph{Places away from $p$.} By (F1), $\alpha$ is an algebraic integer. Poincar\'e duality $H^2\times H^2\to H^4\simeq\Ql(-2)$ is a perfect pairing on which $\Phi$ acts by $q^2$, so $q^2/\alpha$ is also a reciprocal root of $P_2(T)$, hence an algebraic integer. Thus $\alpha$ divides $q^2$, and $\beta$ is a unit at every finite place not above $p$.
\item \emph{Places above $p$.} By Manin's theorem \cite{Man63}, the slopes of $H^2_\crys(\Sbar/W(\kbar))[1/p]$ are the numbers $v(\gamma)/a$, where $\gamma$ runs through the eigenvalues of the $K_0$-linear map $\varphi^a$ on $H^2_\crys$. By (F1), these eigenvalues are the images of the reciprocal roots of $P_2(T)$ under any embedding $\overline{\Q}\to\overline{\Q}_p$. Since all slopes equal $1$, every such image of $\alpha$ has valuation $a=v(q)$, so $\beta$ is a unit at every place above $p$.
\item \emph{Archimedean places.} By (F2) with $i=2$, $|\iota(\beta)|=1$ for every embedding $\iota$.
\end{enumerate}
By (1) and (2), $\beta$ is an algebraic integer, and by (3) and Lemma~\ref{kronecker} it is a root of unity.
\end{proof}

\begin{proposition}[{\cite[Cor.~14.1]{Ope26}}]\label{roots-of-unity}
Let $Y$ be a smooth projective geometrically connected surface over a finite field $k$, let $\ell$ be a prime invertible in $k$, and let $\Phi$ be geometric Frobenius acting on $H=H^2_\et(Y_{\kbar},\Ql(1))$. Then $\Phi$ acts semisimply on the sum of the generalized eigenspaces of $H$ whose eigenvalues are roots of unity.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $S$, $\Sbar$ and $\Phi$ be as in Notation~\ref{notation}, and put $H=H^2_\et(\Sbar,\Ql(1))$.

\emph{Parts (1) for $i=2$, and (2).} By Proposition~\ref{eigenvalues}, all eigenvalues of $\Phi$ on $H$ are roots of unity. By Proposition~\ref{roots-of-unity}, applied to $Y=S$, $\Phi$ is semisimple on $H$. Hence $\Phi^m=1$ on $H$ for some $m\geq1$. Now $\Phi^m$ is the geometric Frobenius of $k_m=\F_{q^m}$, and $S_{k_m}$ is a smooth projective surface over the finite field $k_m$, in which $\ell$ is invertible. By \cite[Thm.~1.1]{Ope26}, every element of $H=H^{\Phi^m=1}$ is the first Chern class of an element of $\Pic(S_{k_m})\otimes\Ql$. Thus $c_1\colon\NS(\Sbar)\otimes\Ql\to H$ is surjective, and it is injective by the nondegeneracy of the intersection pairing \cite{Mat57}. Since $H^2_\et(\Sbar,\Ql)=H(-1)$ and the twist multiplies $\Phi$ by $q$, $\Phi$ is also semisimple on $H^2_\et(\Sbar,\Ql)$.

\emph{Part (1) for $i\neq2$.} The groups $H^0$ and $H^4$ are one-dimensional. The group $H^1_\et(\Sbar,\Ql)$ is, up to a Tate twist, the rational Tate module of the Picard variety of $S$, on which Frobenius is semisimple by Weil's theorem \cite{Mum70}. By Poincar\'e duality, $H^3$ is dual to $H^1$ up to a twist.

\emph{Part (3).} By (2), choose $m\geq1$ and line bundles on $S_{k_m}$ whose classes form a basis of $\NS(\Sbar)\otimes\Q$, of rank $b_2$. Their crystalline first Chern classes are linearly independent in $H^2_\crys\otimes_{K_0}W(k_m)[1/p]$, because crystalline cycle classes compute intersection numbers \cite{GM87}. By (F1), $\dim_{K_0}H^2_\crys=b_2$, so these classes form a basis. The $W(k_m)[1/p]$-linear map $\varphi^{am}=(\varphi^a)^m\otimes\mathrm{id}$ multiplies each of them by $p^{am}=q^m$. Hence $(\varphi^a)^m=q^m$, and $\varphi^a$ is semisimple, because its unipotent part $u$ satisfies $u^m=1$ and hence $u=1$.
\end{proof}

\begin{remark}\label{products}
Tensor products of semisimple endomorphisms are semisimple. By the K\"unneth formula, it follows that Frobenius acts semisimply on the $\ell$-adic cohomology of every product of supersingular surfaces, curves and abelian varieties over $\F_q$.
\end{remark}

\section{Consequences for arbitrary surfaces}

\begin{theorem}[{\cite[Cor.~14.1]{Ope26}}]\label{artin-tate}
Let $k=\F_q$ with $q=p^a$, let $X$ be a smooth projective geometrically connected surface over $k$, put $\overline{X}=X_{\kbar}$, and let $\Phi$ be geometric Frobenius. Let $\NS(X)$ be the image of $\Pic(X)$ in $\NS(\overline{X})$, let $\rho$ be its rank, and let $D_1,\dots,D_\rho\in\NS(X)$ be a basis modulo torsion. Then $\mathrm{Br}(X)$ is finite, and the Artin--Tate formula holds: for every prime $\ell\neq p$,
\[
\lim_{s\to1}\frac{\det\bigl(1-q^{-s}\Phi\mid H^2_\et(\overline{X},\Ql)\bigr)}{(1-q^{1-s})^{\rho}}
=\frac{\#\mathrm{Br}(X)\,\bigl|\det(D_i\cdot D_j)\bigr|}{q^{\alpha(X)}\,\bigl(\#\NS(X)_{\mathrm{tors}}\bigr)^2},
\]
where $\alpha(X)=\chi(X,\mathcal O_X)-1+\dim\Pic^0_{X/k}$.
\end{theorem}

\begin{corollary}\label{square}
Let $k=\F_q$, let $X$ be a smooth projective geometrically connected surface over $k$, and let $\mu_{\mathrm{syn}}(X,1)$ be the rational number defined in \cite{Mon} using the stable Bockstein characteristic of the syntomic cohomology of $X_{\kbar}$. Let $D_1,\dots,D_\rho$ be a basis modulo torsion of the image of $\Pic(X)$ in $\NS(X_{\kbar})$, and put $d_X=|\det(D_i\cdot D_j)|$. Then the rational number
\[
\frac{\mu_{\mathrm{syn}}(X,1)}{|d_X|_p}
\]
is a square. In other words, the answer to \cite[Question~7.5]{Mon} is affirmative.
\end{corollary}

\begin{proof}
By \cite[Prop.~7.6]{Mon}, this holds whenever the Artin--Tate conjecture holds for $X$, and the Artin--Tate conjecture holds for $X$ by Theorem~\ref{artin-tate}.
\end{proof}

\medskip\noindent\textbf{AI declaration.} All the observations in this note are due to the author. The writing of this note was sped up by using a large language model.

\end{document}